\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{lmodern,tabularx,tikz}
\definecolor{ink}{HTML}{204571}
\definecolor{pine}{HTML}{00796F}
\definecolor{clay}{HTML}{B14B21}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\C}{\mathbb C}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Hom}{Hom}
\allowdisplaybreaks
\title[Syzygies of permutation graphs]{The standard representation in the syzygies of permutation graphs in every dimension}
\author{Eren Ercan}
\date{29 December 2026}
\newcommand{\Std}{\operatorname{Std}}
\newcommand{\Tor}{\operatorname{Tor}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The standard representation in the syzygies of permutation graphs in every dimension}}
\begin{document}
\begin{abstract}
Let two ordered configurations of $n$ points in affine $d$-space agree up to permutation. For the reduced union of the permutation graphs we compute all Tor groups over one configuration on the standard representation of the other. For $n,d\ge2$ the projective dimension on this summand is $(n-1)(d-1)$. The last Betti space is a line, and every positive Tor group is concentrated in one internal degree. We give its full equivariant character and determine the derived fibre at every configuration. The local projective dimension depends only on the largest collision. In the plane the partitions in degree $i>0$ are precisely $(p,q,1^{i-1})$, with multiplicity spaces the Schur modules of shapes $(p+i-1,q+i-1)$. In particular each nontrivial hook occurs in just one degree.
\end{abstract}
\maketitle
\tableofcontents
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lXr@{}}\toprule
Setting & Conclusion & Result\\ \midrule
Arbitrary dimension & Purity and the full graded character on the standard summand & \ref{all}\\
$n,d\ge2$ & Projective dimension and the two group actions on the last line & \ref{last}\\
The plane & A Schur module for every nonrow label & \ref{plane}\\
$d\ge2$ & First occurrence of every nonrow label & \ref{first}\\
Any configuration & Fibre character and projective dimension from the collision sizes & \ref{cluster}\\
\bottomrule
\end{tabularx}
\end{center}
\section{The two actions}
The one-mark polygraph in the sense of \cite{H} records a point chosen from a configuration. Let $W$ be the space of linear coordinate functions on affine $d$-space. Write $S$ for the polynomial ring of the ordered points $Y_1,\ldots,Y_n$. In the space of two ordered configurations $X,Y$ let $A$ be the coordinate ring of the reduced union of the graphs $X_i=Y_{\sigma(i)}$ for $\sigma\in\mathfrak S_n$. Define
\[
 T_i=\Hom_{\mathfrak S_X}\big(\Std_n,\Tor_i^S(A,\C)\big),
\]
where $\Std_n$ is the reflection representation. The remaining actions are those of $\mathfrak S_Y$ and $\mathrm{GL}(W)$. Write $[\lambda]$ for a Specht module and $\mathbb S_\lambda$ for a Schur functor.
\begin{theorem}\label{plane}
For $d=2$ and $n\ge2$,
\begin{align*}
 T_0&=[n]\otimes\bigoplus_{j=1}^{n-1}\Sym^j W,\\
 T_i&=\bigoplus_{\substack{p\ge q\ge1\\p+q+i-1=n}}
 [p,q,1^{i-1}]\otimes\mathbb S_{(p+i-1,q+i-1)}W
 \qquad (i\ge1).
\end{align*}
A hook $[n-a,1^a]$ with $1\le a<n$ therefore contributes only in degree $a$, with multiplicity $(\det W)^a\Sym^{n-a-1} W$.
\end{theorem}
Here $[n]$ denotes the trivial representation. For example, on the hook with leg $a$ the theorem proves both vanishings $T_i[n-a,1^a]=0$ for $i<a$ and for $i>a$, where brackets denote a multiplicity space. The planar concentration by the number of boxes below the diagonal also follows from \cite[Theorem~C, $k=1$]{Ordered}. That theorem computes the entire character on the $X$ side as a signed nabla transform of the conjugate $Y$ label. Our formula evaluates its standard coefficient in ordinary Schur modules. In particular for every nonrow $\lambda\vdash n$,
\[
 \langle\nabla s_{\lambda'},s_{(n-1,1)}\rangle =
 \begin{cases}
 (-1)^i s_{(p+i-1,q+i-1)}(q_1,q_2),
   & \lambda=(p,q,1^{i-1}),\\
 0,&\lambda_3\ge2 ,
 \end{cases}
\]
where $q_1,q_2$ are the two grading variables of $\nabla$. Indeed the power $k=1$ uses precisely $A$, and in the first case $i$ boxes lie below the diagonal. We give an independent proof of the Tor calculation. Here taking a multiplicity space on $X$ commutes with the derived fibre over $Y$, and remembering one $X$ point makes the latter accessible in all dimensions.

\section{Remembering one point}
Take invariants for the subgroup permuting $X_2,\ldots,X_n$. Write $Z=X_1$, $R=\Sym W$ for the ring of this point and $B=S\otimes R$. Then
\begin{equation}\label{product}
 A^{\mathfrak S_{n-1}}= B\big/\prod_{j=1}^n I_j,\qquad I_j=(Z-Y_j).
\end{equation}
Indeed invariants lift by averaging. Every power sum in the other $X$ points equals the full power sum on $Y$ minus its summand at $Z$. Power sums generate by expanding products and inducting on the number of distinct labels. The kernel is the intersection of the $I_j$ by reducedness. As in \cite[\S4.2, the case $\ell=1$]{H}, it is their product since the differences are independent coordinate blocks after keeping $Z$. The full $X$-invariants are $S$ by the same argument. The permutation representation on the $n$ choices of mark is trivial plus standard. Thus after taking Tor one removes just the constant summand in degree zero.

Resolve each $I_j$ by the Koszul complex on its $d$ differences truncated to end in $W$ in homological degree zero. Their tensor product resolves the product in \eqref{product} by independence of the blocks, and adjoining $B$ in degree zero resolves the quotient. All terms are free over $S$. At $Y=0$ the resolution becomes
\[
 K^{\otimes_R n}\longrightarrow R,\qquad
 K_e=R\otimes\bigwedge^{e+1} W\quad(0\le e<d),
\]
with the ordinary Koszul differential for $Z$ and the final multiplication into $R$. Put $K^{\otimes n}_e$ in degree $e+1$. The action permutes factors with the homological sign before this shift. Thus the cokernel is $R/(W)^n$, and we have the asserted degree-zero formula in any dimension.

\section{Purity in every dimension}
Put $\mathfrak m=(W)\subset R$, $L_b=K^{\otimes_R b}$ and grade each generator of $K_e$ in internal degree $e+1$. For eigenvalues $x_1,\ldots,x_d$ on $W$ put
\[
 P(t)=\prod_j(1-tx_j)^{-1},\qquad A(t)=1-\prod_j(1-tx_j).
\]
Write $s_\lambda[A(t)]$ for the Schur function with $p_r$ replaced by $1-\prod_j(1-t^rx_j^r)$. Thus the negative signs in the alternating sum are retained at every cycle length.

\begin{theorem}\label{all}
For $n\ge2$ and $d\ge1$ one has $T_0=[n]\otimes\bigoplus_{j=1}^{n-1}\Sym^j W$. For $i>0$, $T_i$ is concentrated in internal degree $n+i-1$ and
\[
 \operatorname{ch} T_i[\lambda]=(-1)^{i-1}[t^{n+i-1}]
 \left(P(t)s_\lambda[A(t)]-\mathbf1_{\lambda=(n)}
                 \sum_{j\ge n}t^j\operatorname{ch}\Sym^jW\right).
\]
In particular the series in parentheses is a polynomial.
\end{theorem}

\begin{proof}
It suffices first to control the homology of $L_b$. For $e>0$ it is concentrated in internal degree $b+e$. In degree zero the kernel of multiplication $H_0(L_b)\to\mathfrak m^b$ is concentrated in degree $b$. Both assertions hold for $b=1$ since $K$ resolves $\mathfrak m$.

Suppose they hold at $b$. Tensor the sequence
$0\to\mathfrak m\to R\to\C\to0$ with $L_b$. The left complex is quasi-isomorphic to $L_{b+1}$ since $L_b$ is bounded and free. The right complex has zero differential, with term $V_e$ in internal degree $b+e$. For $e>0$ reduction
$H_e(L_b)\to V_e$ is injective. Indeed the cycles representing these classes already have the smallest possible degree in their free module. Their coefficients are constants and incoming boundaries have larger degree. Consequently
\[
 H_e(L_{b+1})\simeq V_{e+1}/H_{e+1}(L_b)\qquad(e>0).
\]
In degree zero the same quotient at $e=0$ is the kernel of the surjection onto $\mathfrak m H_0(L_b)$. Multiplication maps the latter isomorphically onto $\mathfrak m^{b+1}$, since its possible kernel is in degree $b$ and its generators have degree $b+1$. This proves the induction, including the kernel statement.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.95cm,y=.74cm,font=\small]
\node[anchor=e] at (-.56,3.25){internal degree};
\foreach \x/\j/\v/\h/\t in {0/3/18/1/17,1/4/15/0/15,2/5/6/0/6,3/6/1/0/1}{
 \node[ink] at (\x,3.25){$\j$};
 \node at (\x,2.3){$\v$};
 \node[clay] at (\x,1.43){$\ifnum\h=1 -1\else 0\fi$};
 \node[pine] at (\x,.35){$\t$};
 \node at (\x,-.55){$T_{\the\numexpr\x+1\relax}$};
}
\node[anchor=e] at (-.56,2.3){$\dim V_{e+1}$};
\node[anchor=e,clay] at (-.56,1.43){$-\dim H_{e+1}(L_2)$};
\draw[ink] (-.45,.92)--(3.45,.92);
\node[anchor=e,pine] at (-.56,.35){quotient dimension};
\node[anchor=e] at (-.56,-.55){$e=0,1,2,3$};
\end{tikzpicture}
\caption{Adding the third point in dimension three. Here $V=L_2/\mathfrak m L_2$ has series $(3t+3t^2+t^3)^2$. Its positive homological degrees lose just the top class of $K/\mathfrak m K$ carried into $H_1(L_2)$. The four remaining dimensions occur with alternating signs in the character.}
\label{fig:add}
\end{figure}

For the character, take the alternating trace on $L_n$. A cycle of length $r$ in the permutation of factors fixes only constant strings of eigenvectors in its tensor basis. A string of degree $e$ per factor contributes sign $(-1)^{re+(r-1)e}=(-1)^e$, including the Koszul sign. Its cycle trace is therefore the indicated substitution for $p_r$. Character orthogonality and the Frobenius formula for Schur functions give $P(t)s_\lambda[A(t)]$. Subtracting the image $\mathfrak m^n$ removes the trivial-label tail. Purity separates the remaining homological degrees, proving the formula.
\end{proof}

\begin{corollary}\label{last}
For $n,d\ge2$ the projective dimension over $S$ of $\Hom_{\mathfrak S_X}(\Std_n,A)$ is $h=(n-1)(d-1)$, and
\[
 T_h=(\sgn_{\mathfrak S_Y})^{d-1}\otimes(\det W)^{n-1}.
\]
For $d=1$ the module is free.
\end{corollary}
\begin{proof}
For $b=n-1$ the last nonzero $V_e$ has $e=h$. Its line survives because the top differential of $L_b$ is injective for $d\ge2$ (project to the summand differentiating the first factor). The calculation gives its character on $\mathfrak S_b$ by permuting top exterior powers. For $n\ge3$ this determines the character of a line on $\mathfrak S_n$. For $n=2$ the alternating transposition trace after subtraction is
\[
 P(t)(1-\textstyle\prod_j(1-t^2x_j^2))-\sum_{j\ge2}t^j\operatorname{ch}\Sym^jW
 =1+t\operatorname{ch}W-\prod_j(1+tx_j).
\]
Its top coefficient gives the same sign after restoring the shift. For $d=1$ multiplication on $L_n$ is injective. The modules are finite over $S$ since the reduced ring embeds in the sum of the graph rings. A minimal graded free resolution now gives the assertions.
\end{proof}

\section{The plane}
Now $K$ has even generators $W$ and one odd generator $\det W$. In the $\lambda$ multiplicity space of the tensor power the term in degree $e$ before shifting is
\begin{equation}\label{terms}
 R\otimes(\det W)^e\otimes
 \bigoplus_{\lambda/\mu\ {\rm vertical},\ |\lambda/\mu|=e,\ \ell(\mu)\le2}
 \mathbb S_\mu W.
\end{equation}
This follows by first choosing the odd positions, on which the group acts by sign, and applying the vertical Pieri rule. For a row of length $n$ this is the two-term presentation of $(W)^n$ by the adjacent relations of its monomials. Indeed symmetrizing the single odd slot gives the relations $y\,e_j-x\,e_{j-1}$ between successive generators, where $e_j$ represents $x^jy^{n-j}$, for $1\le j\le n$. They are independent and generate by division by $x$ or $y$. Thus there is no positive Tor on that label.

All other nonzero terms require $\lambda=(p,q,1^{i-1})$. The lowest degree is $e=i-1$ and there are at most two more differentials. Off $Z=0$ the complex $K$ resolves a free line and locally splits onto it. The indicated nonrow summand of its tensor power is therefore acyclic there.
\[
\begin{array}{c|c|c}
 e & \mu\text{ after deletion} &\text{degree of generators}\\ \hline
 i-1 &(p,q)&n+i-1\\
 i &(p-1,q),\ (p,q-1)&n+i\\
 i+1 &(p-1,q-1)&n+i+1
\end{array}
\]
Discard a pair out of order and omit zeros. The top kernel is zero, since it has finite length inside a free module. The cokernel of that injection has depth at least one at the origin. Hence the middle homology is zero too. Finally put $U=(\det W)^{i-1}\mathbb S_{(p,q)}W$. The three generator spaces in the table are $U,W\otimes U,(\det W)\otimes U$ by Pieri. The alternating character after tensoring with $R$ is just $U$, since $\Sym W$ as a graded series is inverse to $1-W+\det W$. Thus the only homology is $U$ in the lowest degree and the variables of $R$ annihilate it. Restoring the shift proves Theorem \ref{plane}.

\begin{corollary}\label{first}
In every dimension $d\ge2$ a nonrow partition $\lambda$ of length $l$ first occurs in $T_i$ at $i=1+\max(0,l-d)$.
\end{corollary}
\begin{proof}
With fewer than $l-d$ positive homological degrees among the factors there are too many entries in the first column for the even degree-zero space $W$. Formally, first restrict to the degree-zero positions and use branching. Their diagram has at most $d$ rows and at most one further row is added per remaining position. At the first possible degree take $l-d$ degree-one positions if $l>d$, all on one line of $\bigwedge^2 W$. They give a sign representation and deletion of one box in each row below the first $d$ leaves an allowed diagram. For $l\le d$ use just degree zero. There is no outgoing differential on this nonrow summand and the incoming coefficients lie in the maximal ideal of $R$. Its lowest generators survive.
\end{proof}
In particular for $d>2$ a hook of leg two can already occur in degree one. The plane is the last dimension in which the hook bound on this projection holds without a loss.
\section{The fibre along every collision stratum}
Let $M=\Hom_{\mathfrak S_X}(\Std_n,A)$. Suppose $n\ge2$ and $d\ge1$. At a geometric point $y$ of
the configuration space, group equal entries of $y$ into clusters
$B$ of sizes $m_B$. Write $T_i(m)$ for the answer in
Theorem~\ref{all} with $m$ labels, setting $T_i(1)=0$.
The stabilizer of the labelled configuration is $\prod_B\mathfrak S_B$.

\begin{theorem}\label{cluster}
At $y$ one has, as representations of this stabilizer,
\[
 \Tor_i^S(M,\C_y)\simeq
 \begin{cases}
 \C^{\,\#\{B\}-1}\oplus\bigoplus_B T_0(m_B),&i=0,\\
 \bigoplus_B T_i(m_B),&i>0 .
 \end{cases}
\]
Each cluster summand uses its own group and is trivial on the others.
Here we use the ground field of the geometric point and forget
the grading. In particular at any prime $\mathfrak p$ the projective
dimension of $M_{\mathfrak p}$ is $(d-1)(\max_B m_B-1)$,
with the clusters taken at its geometric generic point.
\end{theorem}
\begin{proof}
In the local ring of the base, ideals $I_i,I_j$ from different
clusters sum to the unit ideal. One coordinate of $Y_i-Y_j$ is a
unit. The Chinese remainder theorem splits the one-mark module
in \eqref{product} into a direct sum over clusters. For the summand
at $B$, translate the marked point and its cluster to zero by their
common value. The other ordered coordinates are free variables.
The same resolution gives $T_i(m_B)$ with one additional
constant in degree zero. The constant of the full module embeds
diagonally into these constants. Removing it gives the formulas.
This computation works after extension of the residue field, since
tensoring a free resolution with a field extension commutes with
homology. Corollary~\ref{last} and the residue-field test for a
minimal free resolution give the local projective dimension.
\end{proof}

Thus two simultaneous disjoint double points cost $d-1$ homological
degrees, just as one double point does. In the plane the calculation
for the full ordered module in \cite[Theorem~S and its proof]{Ordered}
counts all the repeated points. The one-mark projection retains the
largest cluster in the last degree.

\subsection*{A question}
For $n\ge4$ what is the graded $\mathfrak S_Y\times\mathrm{GL}(W)$ character of the derived fibre on the $X$-label $(n-2,2)$ in every dimension? Remembering two different points introduces intersections between the two sets of difference ideals, so the tensor resolution in \eqref{product} requires a new argument.

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\email{eren321@gmail.com}
\end{document}